\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.7cm,headheight=14pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs}
\usepackage[colorlinks=true,citecolor=blue,urlcolor=blue,linkcolor=blue,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Squared radii and finiteness of planar five-body central configurations},
 pdfauthor={Kefeng Liu and Yangshanshan Liu}}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\DeclareMathOperator{\ord}{ord}
\allowdisplaybreaks[1]
\title[Squared radii and planar five-body central configurations]
  {Squared radii and finiteness of planar\\ five-body central configurations}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{kefengliu@cqut.edu.cn}
\author{Yangshanshan Liu}
\address[Yangshanshan Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{lyss6133@126.com}
\date{\today}

\begin{document}
\begin{abstract}
We prove that five bodies in the plane with prescribed positive masses admit only finitely many Newtonian central configurations up to similarity. Every physical solution is isolated in the complex equations with signed distances once the multiplier, center of mass, and rotation have been fixed. Our proof uses a local classification at a pole of a squared radius. We study the five squared distances to the center of mass on a putative algebraic curve through a physical solution. At a pole of one squared radius, a second squared radius is finite but varies, and its body has strictly smaller mass. This descent forces all five squared radii to be constant. A separate argument with the two complex coordinate columns excludes a curve with constant squared radii, even when one body lies at the center of mass at the physical solution.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

In the planar Newtonian $N$-body problem the positions of $N$ distinct particles of masses $m_i>0$ satisfy
\[
 \ddot q_i=\sum_{j\ne i}m_j\frac{q_j-q_i}{|q_j-q_i|^3},
 \qquad q_i\in\RR^2 .
\]
We take $N=5$, put $M=\sum_i m_i$, and write $C=M^{-1}\sum_i m_i q_i$ for the center of mass. A configuration is \emph{central} if for some $\lambda>0$
\[
 \sum_{j\ne i}m_j\frac{q_i-q_j}{|q_i-q_j|^3}
       =\lambda(q_i-C),\qquad 1\le i\le5.
\]
Uniform rotation about $C$ at angular speed $\sqrt\lambda$ then gives a relative equilibrium. For fixed masses, how many such shapes are there? We keep the labels fixed and include collinear solutions. We identify configurations under translations, orthogonal transformations (including reflections), and positive dilations. We translate to $C=0$, dilate by $\lambda^{1/3}$ to set the multiplier to one, and rotate so that $q_1-q_2$ is horizontal. The two horizontal directions and the choice of mirror image leave at most finitely many representatives of a shape.

For $q_i=(x_i,y_i)$ write $z_i=x_i+\ii y_i$ and $w_i=x_i-\ii y_i$. In the complexification the two columns $z,w$ are independent. Two subscripts on a coordinate denote a difference, as in $z_{ij}=z_i-z_j$. Introduce symmetric signed distances $r_{ij}=r_{ji}$ and set
\[
 \delta_{ij}=r_{ij}^{-3},\qquad
 Z_{ij}=z_{ij}\delta_{ij},\qquad W_{ij}=w_{ij}\delta_{ij}.
\]
The normalized complex equations are
\begin{equation}\label{eq:cc}
 \begin{gathered}
 r_{ij}^2=z_{ij}w_{ij},\qquad r_{ij}\ne0\quad(i<j),\qquad z_{12}=w_{12},\\
 z_i=\sum_{j\ne i}m_j Z_{ij},\qquad
 w_i=\sum_{j\ne i}m_j W_{ij}\qquad(1\le i\le5).
 \end{gathered}
\end{equation}
Adjoining $s_{ij}$ with $s_{ij}r_{ij}=1$ and using $s_{ij}^3$ for $\delta_{ij}$ gives an affine algebraic set $V$ over $\CC$. A point of $V$ is \emph{physical} if $w_i=\overline{z_i}$ and every $r_{ij}$ is positive. Both columns have mass center zero by the force equations.

\begin{theorem}\label{thm:main}
For every choice of five positive masses, each physical point is isolated in $V$. In particular, the labeled planar Newtonian central configurations form finitely many similarity classes.
\end{theorem}

Isolation concerns the whole complex algebraic set with signed distances. It implies neither a simple root nor nonsingularity of the Jacobian. We make no finiteness assertion for the whole of $V$. The finiteness assertion is the five-body case of Smale's sixth problem on relative equilibria~\cite{Sma98}.

\subsection*{Proof strategy}
Here the global argument uses the five meromorphic functions
\[
                    T_i=z_iw_i .
\]
At a physical point $T_i$ is the squared distance of body $i$ from the center of mass. On a complex curve the product is bilinear and need not be real. We cut out a curve through the specified physical point and choose a label of least mass \emph{among those with nonconstant $T_i$}. At a pole of its squared radius, the local analysis leaves a single pattern of two triples meeting at a label $h$. One triple contracts. The other has three finite nonzero limiting distances. The mass relation of Albouy and Kaloshin \cite[eq.~(40)]{AK12} makes $h$ lighter. The leading term in an exterior force equation shows that $T_h$ varies on the same curve. This contradicts the choice of label. A separate argument starts the descent, since fixing the individual radii alone leaves angles free.

Section~\ref{sec:curve} reduces the proof to two statements about curves. Section~\ref{sec:fixed} excludes constant squared radii. Section~\ref{sec:descent} proves descent in the masses assuming a local description of a pole. Sections~\ref{sec:groups} and~\ref{sec:tight} establish that description independently of the descent argument.
\subsection*{Related proofs and scope}
Moulton~\cite[pp.~12--13]{Mou10} proved uniqueness for each collinear ordering of positive masses, with reverse orders equivalent here. Hampton and Moeckel~\cite[Thm.~1]{HM06} proved planar four-body finiteness. For five bodies Albouy and Kaloshin~\cite[Thms.~2 and~6]{AK12} studied singular sequences and stated finiteness outside an algebraic exceptional set in mass space.

Tomar~\cite[Thm.~1.1 and \S\S2, 5, 7--12]{Tom26} studies the orders of mutual distances on algebraic curves and uses mass conditions and computational certificates. For masses called \emph{settled} there, the exclusion of curves with a nonconstant squared distance and $U\not\equiv0$ also implies isolation at physical points in the corresponding slice. On the rays through permutations of $(1,4,4,4,4)$ and $(1,1,4,4,4)$, the argument uses a separate count of real configurations, giving respectively 306 and 294 classes modulo direct similarities \cite[Thms.~10.1--10.2]{Tom26}.

Chen and Tong~\cite[Thm.~1.1]{CT26} state finiteness subject to the computational assertions in their Appendix~A. Starting from a real arc, they compare the product of all squared distances with the four-products at different points of a curve \cite[Lemmas~3.5--3.6, Prop.~3.7 and Lemma~4.2]{CT26}. A statement about the number of real solutions alone would leave open the possibility of a complex curve through an isolated real point.

Wu~\cite[Lemma~2.2, \S3 and Props.~7.1--7.2]{Wu26} uses a fixed edge to remove rotations and takes inverse distances as variables. His proof gives finiteness of the complex level $X_{m,u}$ for each $u>0$ with $Mu^3\ge E^3$, where $M$ is total mass and $E=\sum_{i<j}m_i m_j$. Constancy of the potential on a component and the physical lower bound then give complex isolation as well. Wu selects a product of four-products according to the masses and studies poles of that product. In our constant-radius argument we also use $T_i(Q)\ge0$ at the physical point $Q$, with at most one equality. We do not deduce finiteness of all complex levels from the potential inequality.

\subsection*{Relation to our earlier proof}
Both assertions of Theorem~\ref{thm:main} were stated in \cite[Thm.~1.2]{LL26a}. The proof here uses the reciprocal balancing idea of \cite[\S3]{AK12}. We give the potential estimate of \cite[Lemma~3.1]{LL26a} with a strict inequality by excluding five equidistant points in the plane.

In the first public version~\cite[p.~4 and proofs of Lemmas~2.2 and~2.3, pp.~8 and~11]{LL26a}, we used \cite[Prop.~8]{AK12} to keep only Diagrams~1--8 when a four-product diverges. That inference misses Diagram~9. In the labeling of \cite[\S8.9.2]{AK12}, $|r_{23}|$ has order $\varepsilon$ while $|r_{15}|,|r_{24}|,|r_{34}|$ have order $\varepsilon^{-1/2}$. Consequently
\[
  |r_{15}^2 r_{23}^2 r_{24}^2 r_{34}^2|
       \asymp \varepsilon^{-1}.
\]
This is a test of the proposed exclusion at the stated scales. It does not establish that a solution curve realizes those scales. In the longer revision of \cite{LL26a}, the subsection \emph{The exclusion of Diagram~9} treats this case directly. Appendix~C of that revision revisits the four-product argument and the codimension estimate of \cite{AK12}. The longer proof also gives a numerical upper bound for isolated solutions.

Here we prove the same main theorem without using those additional conclusions, the full list of diagrams or a global choice of four-products. We derive the local estimates, including the alternating cycle in Section~\ref{sec:groups}. For a contracting triple, Lemmas~\ref{lem:scales} and~\ref{lem:unequal} control the exterior scales. When the two exterior labels are close to each other and attach to different members of the triple, \eqref{eq:close} in Lemma~\ref{lem:close} gives the contradiction. The remaining case is treated in Section~\ref{subsec:identify}, where we recover the label of the original pole.
\section{A curve through a physical point}\label{sec:curve}

Put
\[
 E=\sum_{i<j}m_i m_j,\qquad I=\sum_i m_i T_i,\qquad
 U=\sum_{i<j}\frac{m_i m_j}{r_{ij}} .
\]

\begin{lemma}\label{lem:curve}
If a physical point $Q$ lies on a positive-dimensional irreducible component of $V$, there is a compact connected Riemann surface $X$ on which the affine coordinates are meromorphic and take their prescribed values at a point above $Q$. The identities in \eqref{eq:cc} hold in $\CC(X)$. Individual distances can have zeros or poles outside the affine locus. Some $r_{ij}$ has a pole. With $U_0=U(Q)$ we have
\begin{align}
 I=U=U_0,\qquad &M^{1/3}U_0>E, \label{eq:const}\\
 MT_i=\sum_{j\ne i}m_jr_{ij}^2-I,\qquad
 &\sum_{i<j}m_i m_jr_{ij}^2=MI . \label{eq:inertia}
\end{align}
\end{lemma}

\begin{proof}
Give the component its reduced structure. On an irreducible component through $Q$ of dimension greater than one, choose a nonconstant coordinate $f$ and intersect with $f=f(Q)$. The function $f-f(Q)$ is a nonzero nonunit in the affine coordinate domain. Every minimal prime over its principal ideal has height one. By the dimension formula each irreducible component of the section has dimension one less. Keep one through $Q$ and repeat to obtain an irreducible affine curve through $Q$. Here we used the principal ideal theorem and the dimension formula \cite[Chap.~I, Thms.~1.8A and~1.11A]{Har77}. The normalization of the projective closure is finite and surjective, so it has a point above $Q$ even when $Q$ is singular. The normalized curve is smooth and projective. Its analytification is a compact connected Riemann surface $X$ \cite[Chap.~I, \S6 and App.~B, \S1]{Har77}. The coordinate functions pull back with the prescribed values. This construction requires no real arc through $Q$. In comparison, the construction in \cite[\S2.1]{LL26b} starts with a real Nash arc and uses a plane model.

If all the $r_{ij}^2$ were constant, then $y_{12}=0$ and $x_{12}^2=r_{12}^2\ne0$ would fix $x_{12}$ up to sign. Subtracting the squared distances of each remaining point to $1$ and $2$ fixes $x_{i1}$, and then $y_{i1}^2$ is fixed. The center of mass fixes the translation. The choices of the distance signs are also finite, which is impossible on an affine curve. Thus some $r_{ij}$ is nonconstant and has a pole by compactness~\cite[Chap.~I, Thm.~3.3]{Gri89}.

Summing the first force equation against $m_i w_i$ gives $I=U$. Differentiating the distance relations and collecting terms by vertex gives
\[
 \dd U=-\frac12\sum_{i<j}m_i m_j\delta_{ij}
       (w_{ij}\dd z_{ij}+z_{ij}\dd w_{ij})
       =-\frac12\sum_i m_i(w_i\dd z_i+z_i\dd w_i)
       =-\tfrac12\dd I .
\]
Thus both are constant. Expanding $z_{ij}w_{ij}$ and using the two center equations gives \eqref{eq:inertia}. At $Q$, strict convexity of $s\mapsto s^{-1/2}$ and the weights $m_i m_j/E$ give
\[
             \frac{U_0}{E}>\left(\frac{MU_0}{E}\right)^{-1/2},
\]
since five distinct points in the real plane cannot be equidistant. This proves \eqref{eq:const}. The strict bound comes from the physical point only. At a complex boundary point we use $M^{1/3}|U_0|>E$ and the triangle inequality for finite sums or groups of terms with finite limits.
\end{proof}

\subsection{Identities for subsets}
For a nonempty set of labels $G$ write
\[
 B_G=\sum_{s\in G}m_s,\qquad E_G=\sum_{\substack{s<u\\s,u\in G}}m_sm_u,
 \qquad U_G=\sum_{\substack{s<u\\s,u\in G}}\frac{m_sm_u}{r_{su}},
\]
and denote its mass center by $(C_{G,z},C_{G,w})$. For any partition $\mathcal P$ into at least two nonempty sets,
\begin{equation}\label{eq:block}
                  \sum_{G\in\mathcal P}E_G(M/B_G)^{1/3}<E .
\end{equation}
Indeed, $E_G\le B_G^2/2$ and $(1+x)^{1/3}\le1+x/3$ for $x\ge0$. The excess over $\sum_G E_G$ on the left is at most $\sum_G B_G(M-B_G)/6$, one third of the sum of the mass products between distinct sets. The decomposition of inertia is
\begin{equation}\label{eq:group}
 I=\sum_{G\in\mathcal P}\left(B_G C_{G,z} C_{G,w}
       +\frac{1}{B_G}\sum_{\substack{s<u\\s,u\in G}}m_s m_u r_{su}^2\right).
\end{equation}
For $h\in G$, summation of the internal forces in pairs gives
\begin{equation}\label{eq:internal}
 U_G=\sum_{s\in G}m_s z_{sh}
                 \left(w_s-\sum_{p\notin G}m_p W_{sp}\right).
\end{equation}
Finally split the four labels other than $h$ into $J$ and $J'$. Multiply the $w$ equation by $m_s z_{sh}$, subtract the $z$ equation times $m_s w_{sh}$, and sum over $s\in J$. The forces inside $J$ cancel in pairs and the force from $h$ has zero moment. We obtain
\begin{equation}\label{eq:torque}
 w_h\sum_{s\in J}m_s z_{sh}-z_h\sum_{s\in J}m_s w_{sh}
 =\sum_{\substack{s\in J\\p\in J'}}\frac{m_sm_p}{r_{sp}}
       \left(\frac{z_{sh}}{z_{sp}}-\frac{w_{sh}}{w_{sp}}\right).
\end{equation}
In particular, if the right side is $o(1)$, we may replace $\sum_{s\in J}m_s z_{sh}w_s$ by $\sum_{s\in J}m_s w_{sh}z_s$ in $I=\sum_n m_n z_{nh}w_n$, with error $o(1)$.

\subsection{The two alternatives}
In what follows $X$ and $Q$ are as in Lemma~\ref{lem:curve}. We write $\ord_P$ for the order of a meromorphic function at $P$, with $\ord_P 0=+\infty$.

\begin{proposition}\label{prop:fixed}
The five functions $T_1,\ldots,T_5$ cannot all be constant on $X$.
\end{proposition}

\begin{proposition}[Descent in the masses]\label{prop:descent}
If $T_i$ has a pole at $P\in X$, there is a label $h$ such that
\begin{equation}\label{eq:order}
 m_h<m_i,\qquad T_h(P)\ne\infty,\qquad
 0<2\ord_P(T_h-T_h(P))\le-\ord_P T_i .
\end{equation}
\end{proposition}

\begin{proof}[Deduction of Theorem~\ref{thm:main}]
If a physical point were not isolated, Lemma~\ref{lem:curve} would give a curve $X$. Choose $i$ of least mass among the labels with nonconstant $T_i$, a nonempty set by Proposition~\ref{prop:fixed}. The function $T_i$ has a pole. Proposition~\ref{prop:descent} gives a strictly lighter body $h$ with $T_h$ nonconstant on this very curve, a contradiction. The new function is finite at that pole of $T_i$ and we need not continue the argument at the same point. Every isolated point is an irreducible component of $V$, of which there are only finitely many. Every physical similarity class has a representative in $V$. This proves both assertions.
\end{proof}

\subsection{Conventions for limits}
We approach a point of $X$ by a sequence in the affine locus. Passing to subsequences, we take limits of the finitely many ratios under consideration in the Riemann sphere. A superscript $0$ denotes a limit. We write $f\asymp g$ when $|f|/|g|$ is bounded above and below by positive constants. Constants in the estimates may depend on the fixed masses and the chosen subsequence. For local estimates we may exchange the columns or apply
\[
                  (z,w)\longmapsto(\alpha z,\alpha^{-1}w),
                  \qquad \alpha\in\CC^\times ,
\]
separately at each term. This may leave the rotation section, but preserves the force and distance equations, the $T_i$, and all the identities above. Orders on $X$ will only be taken for functions in the original meromorphic solution.

\section{Curves with constant squared radii}\label{sec:fixed}

\begin{proof}[Proof of Proposition~\ref{prop:fixed}]
Suppose $T_i=\tau_i=T_i(Q)\ge0$ for every $i$. At most one $\tau_i$ is zero, since the points at $Q$ are distinct. Approach a pole of a mutual distance and put
\[
 L=\max_i|z_i|,\qquad N=\max_i|w_i|,\qquad
 \eta=(LN)^{-1/2},\qquad a_i=\lim z_i/L,\quad b_i=\lim w_i/N .
\]
We have $\eta\to0$ since $|r_{ij}|^2\le4LN$. The sets $A=\{i:a_i\ne0\}$ and $B=\{j:b_j\ne0\}$ are disjoint, since $a_i b_i=0$. Each has at least two elements by the center equations. For $i\in A$, $j\in B$ we have
\begin{equation}\label{eq:H}
 H_{ij}=\lim\frac{1}{\eta r_{ij}},\qquad H_{ij}^2=-\frac{1}{a_i b_j},
 \qquad Z_{ij}=O(\eta/N),\qquad W_{ij}=O(\eta/L).
\end{equation}
Here $w_i=\tau_i/z_i$ on $A$ and $z_j=\tau_j/w_j$ on $B$. The signs of the square roots in \eqref{eq:H} are unrestricted.

\smallskip
\noindent\emph{Case 1. The two sets exhaust the labels.}
Exchanging columns if necessary, write $A=\{1,2\}$, $B=\{3,4,5\}$, $p=m_1+m_2$, $q=M-p$. Since $m_1a_1+m_2a_2=0$, we have $|z_{12}|\asymp L$. Subtraction of the $z$ equations for $1,2$ gives $r_{12}^3\to p$. The $z$ center equation and $z_j=O(1/N)$ for $j\in B$ yield
\[
               z_2/z_1=-m_1/m_2+O(\eta^2).
\]
Now $r_{12}^2=(z_1-z_2)(\tau_1/z_1-\tau_2/z_2)$ depends only on this ratio. Its limit is nonzero, so $r_{12}=r_{12}^0+O(\eta^2)$. For $i\in A$ let $i'$ be the other label in $A$. Multiplying the $w$ equation by $z_i$ gives
\[
 \tau_i-m_{i'}\delta_{12}\left(\tau_i-\frac{z_i}{z_{i'}}\tau_{i'}\right)
        =\sum_{j\in B}\frac{m_j}{r_{ij}}\frac{z_i}{z_i-z_j}.
\]
The right side tends to zero. Each factor on the left differs from its limit by $O(\eta^2)$, so the entire left side is $O(\eta^2)$. Divide by $\eta$ to obtain
\begin{equation}\label{eq:cancel}
                   \sum_{j\in B}m_j H_{ij}=0\qquad(i=1,2).
\end{equation}

On $B$ the coordinates $(Nz_j,w_j/N)$ tend to $(v_j,b_j)=(\tau_j/b_j,b_j)$. By \eqref{eq:H} the external forces in these columns are $O(\eta)$ and $O(\eta^3)$, respectively. Summing the equations over $B$ with the mass weights gives $\sum_{j\in B}m_j v_j=\sum_{j\in B}m_j b_j=0$. The three internal distances are bounded. If all tend to zero, every pair agrees in at least one limiting coordinate, so one whole column is constant. Indeed, two points differing in one column agree in the other, and the third must agree with them in that other column. The constant column would be zero, contrary to $b_j\ne0$ and the fact that at most one $\tau_j$ vanishes. If just one or two distances tend to zero, a vertex is incident to exactly one such pair $jk$. Its two force equations bound both $NZ_{jk}$ and $W_{jk}/N$, whose product is $r_{jk}^{-4}$. Thus all three limiting distances are nonzero.

Define the operator on $\CC^B$ by
\[
              (D u)_j=\sum_{k\in B\setminus\{j\}}m_k\delta^0_{jk}(u_j-u_k).
\]
We have $D v=v$ and $D b=b$. If $v,b$ are independent, they span the plane of vectors of mass mean zero. As $D\mathbf1=0$, it follows that $Du=u-\mathbf1\sum_{j\in B}m_j u_j/q$. The off-diagonal entries give $\delta^0_{jk}=1/q$. All terms between $A$ and $B$ in $U$ tend to zero. Hence \eqref{eq:block} gives
\[
            M^{1/3}U_0\le m_1m_2(M/p)^{1/3}+E_B(M/q)^{1/3}<E ,
\]
contrary to \eqref{eq:const}. Otherwise $v=\kappa b$ with $\kappa\ne0$. The physical values $\tau_j$ are nonnegative, and $\tau_j=\kappa b_j^2\ne0$ for every $j\in B$. Thus the $b_j$ lie on one real line through the origin in $\CC$. Both rays occur by the center equation, and one contains a single $b_j$. For fixed $i\in A$, \eqref{eq:H} sends the rays to two perpendicular real lines for the $H_{ij}$. Each square-root sign can change independently, but the line containing a single nonzero term still precludes \eqref{eq:cancel}.

\smallskip
\noindent\emph{Case 2. Each set has two elements.}
Write $A=\{1,2\}$ and $B=\{3,4\}$. If $\tau_5>0$, the estimates $z_5=o(L)$ and $w_5=o(N)$ imply $L|w_5|,N|z_5|\to\infty$. All distances between distinct sets of the partition $A,B,\{5\}$ then diverge. Subtracting the two $z$ equations on $A$ and the two $w$ equations on $B$, each time dividing by the corresponding coordinate difference, gives $r_{12}^3\to m_1+m_2$ and $r_{34}^3\to m_3+m_4$. Once more the limiting potential violates \eqref{eq:const} by \eqref{eq:block}.

It remains to consider $\tau_5=0$. In the meromorphic function field $z_5w_5=0$, so one factor vanishes identically. Interchanging columns and pairs if necessary, suppose $z_5\equiv0$. We impose no such condition on $w_5$. For $j\in B$ we have $r_{j5}^2=\tau_j-z_jw_5\to\tau_j>0$. Put $d_j=\lim\delta_{j5}$, $q=m_3+m_4$, $e=m_5$. The ratio $b_3/b_4=-m_4/m_3$ implies that $(b_3-b_4)(\tau_3/b_3-\tau_4/b_4)$ is positive. Dividing the $w$ equations by $w_j$ gives
\[
              1=q\delta_{34}^0+e d_3=q\delta_{34}^0+e d_4 .
\]
Thus $d_3=d_4=d$ and $\tau_3=\tau_4=\tau$. In particular,
\begin{equation}\label{eq:d}
         (r_{34}^0)^2=\frac{q^2\tau}{m_3m_4}\ge4\tau,\qquad
                   |\delta_{34}^0|\le |d|/8 .
\end{equation}

Let $S_B=m_3w_3+m_4w_4=-e w_5+O(1/L)$. On the branch with the prescribed limit,
\[
 \delta_{j5}=d(1-w_5/w_j)^{-3/2}
       =d\left(1+\tfrac32 w_5/w_j+O(|w_5/N|^2)\right).
\]
Consequently $\delta_{j5}w_{j5} =d(w_j+w_5/2)+O(|w_5|^2/N)$. Summing the two weighted $w$ equations on $B$ gives
\begin{equation}\label{eq:zero}
 (1-ed)S_B=\tfrac12 e d q\,w_5+O(|w_5|^2/N)+O(\eta/L).
\end{equation}
Since $1-ed=q\delta_{34}^0$, substitution of $S_B$ leaves a coefficient of modulus
\[
 e q|\delta_{34}^0+d/2|\ge e q(|d|/2-|\delta_{34}^0|)
                \ge 3e q|d|/8>0
\]
by \eqref{eq:d}, irrespective of the signs. Since $|w_5|^2/N=o(|w_5|)$ when $w_5\ne0$, we get $w_5=O(1/L)$. It follows that
\[
 w_3/w_4=-m_4/m_3+O(\eta^2),\qquad
 \delta_{j5}=d+O(\eta^2),\qquad
 \delta_{34}=\delta_{34}^0+O(\eta^2),
\]
where the last estimate uses $r_{34}^2=\tau(w_3-w_4)(1/w_3-1/w_4)$. For $j\in B$ write $j'$ for the other label. The $z$ equation times $w_j$ becomes
\[
 (1-e\delta_{j5})\tau-m_{j'}\delta_{34}\tau(1-w_j/w_{j'})
     =\sum_{i\in A}\frac{m_i}{r_{ij}}\frac{w_j}{w_j-w_i}.
\]
As in Case~1 the left side tends to zero and is $O(\eta^2)$. Division by $\eta$ gives $\sum_{i\in A}m_i H_{ij}=0$. This is impossible since $(H_{1j}/H_{2j})^2=a_2/a_1<0$.
\end{proof}

\section{Descent at a pole}\label{sec:descent}

The next lemma isolates the only local geometry needed in the proof. We prove it in Sections~\ref{sec:groups} and~\ref{sec:tight}.

\begin{lemma}[Local form of a pole]\label{lem:shape}
Suppose $T_i$ has a pole at $P$. Along a subsequence tending to $P$, after a reciprocal rescaling of the columns and possibly interchanging them, the other labels can be denoted by $j,h,k,l$ as follows. Put
\[
       K=w_{ij},\qquad L=\max_{p=k,l}|z_{ph}|,\qquad
       D=L|K|,\qquad r=r_{ij}.
\]
For $s\in\{i,j\}$ and $p\in\{k,l\}$ we have
\begin{equation}\label{eq:shape}
 \begin{gathered}
 D\to\infty,\qquad |z_{kh}|,|z_{lh}|,|z_{kl}|\asymp L,\qquad
 |r_{kh}|,|r_{lh}|,|r_{kl}|\asymp1,\\
 w_h,w_k,w_l=O(1/L),\qquad r\to0,\qquad |r_{sh}|\asymp|r|,\\
 |w_{sh}|\asymp|K|,\qquad |z_{sh}|\asymp |r|^2/|K|,\qquad
 |r_{sp}|\asymp\sqrt D .
 \end{gathered}
\end{equation}
Exactly the two labels $i,j$ have poles of their squared radii at $P$. The prescribed label can therefore be retained as $i$.
\end{lemma}

Thus the two triples $\{i,j,h\}$ and $\{k,l,h\}$ have one common label. The first contracts in all its mutual distances. All five $z$ coordinates are $O(L)$ by the center equation. Hence $T_h,T_k,T_l$ have finite limits, and $T_j$ must have a pole since $I=U_0$. Also $T_i=z_hw_i+O(|r|^2)$ and $|w_i|\asymp|K|$, so
\begin{equation}\label{eq:inf}
                              |Kz_h|\longrightarrow\infty .
\end{equation}
Throughout this section we assume \eqref{eq:shape}, use $s,p$ as in the lemma, and put
\[
       (m_i,m_j,m_h,m_k,m_l)=(a,b,e,c,d),\qquad S=a+b .
\]

\subsection{The contracting triple}
Define
\[
 u=\frac{w_{ih}}K,\quad v=\frac{z_{ih}K}{r^2},\quad
 \gamma_i=\frac{r_{ih}}r,\quad\gamma_j=\frac{r_{jh}}r,\quad u_0=\frac bS .
\]
The mass equality in \eqref{eq:mass} is the positive root of $e^2(a+b)^4=a^3 b^3$ from \cite[pp.~577--578, eq.~(40)]{AK12}. See also \cite[eq.~(9.1)]{LL26a}, \cite[Prop.~11.4]{CT26} and \cite[\S11]{Wu26} for the related mass and distance restrictions. We derive it here under \eqref{eq:shape}, without assuming the additional conditions of a particular diagram.
\begin{lemma}\label{lem:inner}
The masses and scales satisfy
\begin{align}
 &e=\frac{(ab)^{3/2}}{S^2}<\min(a,b),\qquad
 \gamma_i,\gamma_j\longrightarrow-\sqrt{ab}/S,\qquad v\to a/S,
 \label{eq:mass}\\
 &a\ne b,\qquad rK z_h\to b-a,\qquad
 |u-u_0|\asymp |r|^3,\qquad D|r|^3=O(1). \label{eq:rates}
\end{align}
\end{lemma}

\begin{proof}
From $z_{ij}=r^2/K$ we obtain $\gamma_i^2=uv$ and $\gamma_j^2=(1-u)(1-v)$. The center equation reads
\[
 K(Su-b)=-M w_h-cw_{kh}-dw_{lh}=O(1/L),\qquad u=u_0+O(1/D).
\]
Each $W_{sp}$ is $O(|K|D^{-3/2})$. Multiply the $w$ equations for $i,j$ by $r^3/K$ and $-r^3/K$, respectively. We get
\begin{equation}\label{eq:inner}
 b+\frac{e u}{\gamma_i^3}=r^3(u+o(1)),\qquad
 a+\frac{e(1-u)}{\gamma_j^3}=r^3(1-u+o(1)).
\end{equation}
Both cubes tend to $-e/S$. The identity
\begin{equation}\label{eq:squares}
                 \frac{\gamma_i^2}{u}+\frac{\gamma_j^2}{1-u}=1
\end{equation}
forces both squares to tend to $(e/S)^{2/3}$. A single nonreal choice would leave a nonzero imaginary part, and two nonreal choices would give negative real part. Substitution yields \eqref{eq:mass}, since $(e/S)^{2/3}=ab/S^2$ and $e/a=b\sqrt{ab}/S^2<1$, with the same bound after exchanging $a,b$.

Use the branches of fractional powers positive at the limiting positive arguments. Solving \eqref{eq:inner} for the squares and inserting them in \eqref{eq:squares} gives
\begin{equation}\label{eq:F}
 \begin{aligned}
 1&=F(u)+\frac{2}{3S}r^3+o(|r|^3),\\
 F(u)&=(e/b)^{2/3}u^{-1/3}+(e/a)^{2/3}(1-u)^{-1/3}.
 \end{aligned}
\end{equation}
Indeed the first summand of $F$ acquires the factor $[1-r^3(u+o(1))/b]^{-2/3}$, and the second acquires the analogous factor with $(1-u)/a$ in place of $u/b$. Both ratios tend to $1/S$. The summands at $u_0$ are $a/S$ and $b/S$. Differentiation gives
\[
F(u_0)=1,\quad F'(u_0)=\tfrac13(b/a-a/b),\quad
 F''(u_0)=\tfrac49 S(a/b^2+b/a^2)>0 .
\]
The first nonzero term of $F(u)-1$ in the complex Taylor expansion therefore gives
\[
 |u-u_0|\asymp
 \begin{cases}
 |r|^3 &\text{if }a\ne b,\\
 |r|^{3/2}&\text{if }a=b .
 \end{cases}
\]

Since $Z_{ip}=O(1/(|K|\sqrt D))$, the $z$ equation at $i$ gives
\begin{equation}\label{eq:zinner}
 rK z_h=b+\frac{ev}{\gamma_i^3}+O(|r|^3+|r|/\sqrt D).
\end{equation}
If $a=b$, then \eqref{eq:inner} gives $\gamma_i^3=-e/S+O(|r|^{3/2})$, and $v=\gamma_i^2/u=a/S+O(|r|^{3/2})$. The first two terms on the right of \eqref{eq:zinner} sum to $O(|r|^{3/2})$. Division by $r$ gives $Kz_h=O(|r|^{1/2}+D^{-1/2})\to0$, in contradiction with \eqref{eq:inf}. Hence $a\ne b$ and the sum tends to $b-a$. Combining the two estimates on $u-u_0$ proves \eqref{eq:rates}.
\end{proof}

\subsection{The moment about the common point}
Rescale by the outer $z$ span and choose one square root $t$ for each term of the sequence. Set
\[
 \xi_n=z_n/L,\qquad \upsilon_n=Lw_n,\qquad t^2=1/(LK),\qquad
 X_p=\xi_{ph},\qquad Y_p=\upsilon_{ph}.
\]
Then $|t|=D^{-1/2}\to0$. By \eqref{eq:shape}, $X_k,X_l,X_k-X_l$ and $Y_k,Y_l,Y_k-Y_l$ have finite nonzero limits after passage to a subsequence. The quantities $\xi_h,\upsilon_h$ are bounded. Write $\omega_i=b/S$, $\omega_j=-a/S$. We have
\begin{equation}\label{eq:small}
 \xi_{sh}=O(|r|^2|t|^2),\qquad
 t^2\upsilon_{sh}=\omega_s+O(|r|^3)=\omega_s+O(|t|^2)
\end{equation}
by Lemma~\ref{lem:inner}.

\begin{lemma}\label{lem:ratio}
We have $\xi_h^0\ne0$, $|r|\asymp |t|^2$, and
\begin{equation}\label{eq:ratio}
                       X_k/X_l=X_k^0/X_l^0+O(|t|^2).
\end{equation}
\end{lemma}

\begin{proof}
In \eqref{eq:torque} take $J=\{i,j\}$ and $J'=\{k,l\}$. The first term on the left is $O(|r|^2/D)$. The second is $O(|r|^2)$, since $\sum_{s\in J}m_sw_{sh}=SK(u-u_0)$ and $rKz_h=O(1)$. At this stage we know only the coarse bound $|r|^2/|t|=|r|^2\sqrt D=O(|r|^{1/2})$ from $D|r|^3=O(1)$ in \eqref{eq:rates}.

For each $p$ fix a branch of $\sqrt{X_p}$ near its nonzero limit. By \eqref{eq:small}, $t^2 r_{sp}^2=-\omega_s X_p+O(|t|^2)$. After selecting the signs on a subsequence we can write
\begin{equation}\label{eq:cross}
 \frac{1}{t r_{sp}}=\frac{P_{sp}}{\sqrt{X_p}}+O(|t|^2),\qquad
 P_{ip}=\pm\ii\sqrt{S/b},\qquad P_{jp}=\pm\sqrt{S/a}.
\end{equation}
The same $t$ is used for all four pairs, and the original signed distances are retained. For $P_p=aP_{ip}+bP_{jp}$ this gives
\[
              |P_p|^2=S(a^2/b+b^2/a)>0 .
\]
The parentheses on the right of \eqref{eq:torque} equal $-1+O(|t|^2)$, since $z_{sh}/z_{sp}=O(|r|^2/D)$ and $w_{sh}/w_{sp}=1+O(1/D)$. Dividing by $t$ yields
\begin{equation}\label{eq:balance}
 \frac{cP_k}{\sqrt{X_k}}+\frac{dP_l}{\sqrt{X_l}}
            =O\left(|t|^2+\frac{|r|^2}{|t|}\right)=o(1).
\end{equation}
Hence $X_k^0/X_l^0=(cP_k/(dP_l))^2$. This ratio cannot be negative real. Otherwise $P_k/P_l$ would be purely imaginary of modulus one, so $P_k=\pm\ii P_l$. Comparison of the absolute values of the real parts would give $b\sqrt{S/a}=a\sqrt{S/b}$ and hence $a=b$.

The $z$ center equation gives $M\xi_h=-cX_k-dX_l+O(|r|^2|t|^2)$. Thus $\xi_h^0\ne0$. Now $(r/t^2)\xi_h=rKz_h\to b-a\ne0$, so $|r|\asymp |t|^2$. Returning to \eqref{eq:balance}, the error improves to $O(|t|^2)$. Moving one term to the other side and squaring gives \eqref{eq:ratio}, since the two terms have nonzero limits.
\end{proof}

\subsection{Variation of the lighter body's squared radius}

\begin{proof}[Proof of Proposition~\ref{prop:descent} assuming Lemma~\ref{lem:shape}]
We know $m_h<m_i$ and $T_h(P)$ is finite. To control its variation, put
\[
 \widehat z_n=\xi_n/\xi_h,\qquad \widehat w_n=\xi_h\upsilon_n,\qquad
 x_p=\widehat z_{ph}=X_p/\xi_h,\qquad y_p=\widehat w_{ph}=\xi_h Y_p .
\]
Here $x_p,y_p$ denote relative coordinates in this rescaling. Then $\widehat z_h=1$, $\widehat w_h=T_h$, and
\begin{equation}\label{eq:hatted}
 \widehat z_{sh}=O(|t|^6),\qquad \widehat w_s=O(|t|^{-2}),\qquad
 \sum_{s=i,j}m_s\widehat w_{sh}
       =\xi_h S(u-u_0)/t^2=O(|t|^4).
\end{equation}
The last bound uses cancellation between the two terms. The center equation and \eqref{eq:ratio} give
\[
 c x_k+d x_l=-M+O(|t|^6),\qquad x_k/x_l=x_k^0/x_l^0+O(|t|^2).
\]
Since $c x_k^0/x_l^0+d=-M/x_l^0\ne0$, we have $x_p=x_p^0+O(|t|^2)$.

Let $\rho=|T_h-T_h(P)|+|t|^2$. The $w$ center equation and $I=\sum_n m_n\widehat z_{nh}\widehat w_n$ give, by \eqref{eq:hatted},
\begin{equation}\label{eq:linear}
 \begin{aligned}
 c y_k+d y_l&=-M T_h+O(|t|^4),\\
 c x_k y_k+d x_l y_l&=U_0-T_h(c x_k+d x_l)+O(|t|^4).
 \end{aligned}
\end{equation}
Indeed, the center equation $\sum_n m_n\widehat w_n=0$ gives
\[
 \begin{aligned}
 I&=\sum_n m_n(\widehat z_n-1)\widehat w_n\\
  &=\sum_{s=i,j}m_s\widehat z_{sh}\widehat w_s
           +\sum_{p=k,l}m_p x_p(T_h+y_p).
 \end{aligned}
\]
Each of the first two \emph{shifted} terms is $O(|t|^4)$ by \eqref{eq:hatted}. The unshifted terms have poles. The determinant $cd(x_l-x_k)$ stays away from zero because $|z_{kl}|\asymp L$ and $\xi_h^0\ne0$. Subtracting the limiting equations gives $y_p=y_p^0+O(\rho)$. Thus $r_{ph}^2=x_py_p$ and $r_{kl}^2=(x_k-x_l)(y_k-y_l)$ differ from their nonzero limits by $O(\rho)$. The same estimate holds for $\delta_{ph}=r_{ph}^{-3}$ and $\delta_{kl}=r_{kl}^{-3}$ on the chosen branches.

The $w$ equation for $k$ in the new coordinates reads
\begin{equation}\label{eq:residual}
 R_k:=T_h+y_k-e\delta_{kh}y_k-d\delta_{kl}(y_k-y_l)
             =\sum_{s=i,j}\frac{m_s}{r_{ks}\widehat z_{ks}} .
\end{equation}
The right side tends to zero, so the left side has zero constant term and $R_k=O(\rho)$. But $\widehat z_{ks}\to x_k^0\ne0$, and \eqref{eq:cross} gives
\begin{equation}\label{eq:first}
                   \lim\frac{R_k}{t}
                     =\frac{P_k}{x_k^0\sqrt{X_k^0}}\ne0 .
\end{equation}
It follows that $|t|\le C\rho$ for some $C>0$. Absorbing $C|t|^2$ yields $|T_h-T_h(P)|\ge |t|/(2C)$. In particular $T_h$ varies. Since $t^2T_i\to\xi_h^0\omega_i\ne0$, the meromorphic function $T_i(T_h-T_h(P))^2$ has modulus bounded below by a positive constant on this subsequence. A meromorphic function of positive order would tend to zero along every sequence, so its order at $P$ is at most zero. This proves \eqref{eq:order}. In fact $|r_{ik}|\asymp|t|^{-1}$ and $|T_i|\asymp |t|^{-2}$ imply $-\ord_P T_i=-2\ord_P r_{ik}$, an even integer. We need neither a meromorphic choice of $t$ nor noncollinearity of the limiting triple.
\end{proof}

\section{The local form in the absence of tight clusters}\label{sec:groups}

We now prove Lemma~\ref{lem:shape} using only Section~\ref{sec:curve} and the assumption that some $T_i$ has a pole at $P$. In particular, at least one distance diverges by \eqref{eq:inertia}. During the classification we relabel freely. At the end we identify the two labels whose squared radii have poles.
\begin{center}
\small
\begin{tabular}{@{}p{.37\linewidth}p{.56\linewidth}@{}}
\toprule
Case at a radius pole & Consequence\\
\midrule
No tight cluster, a pair component &
Lemma~\ref{lem:pairs} excludes all three partitions of the
other labels.\\
No tight cluster, no pair component &
Two triples meet once. Only the mixed case in
Lemma~\ref{lem:triples} remains.\\
At least one tight cluster &
Lemma~\ref{lem:sizes} leaves one triple and two exterior labels.\\
Exterior spans unequal, or exterior labels close &
Lemmas~\ref{lem:scales}--\ref{lem:close} exclude these cases.\\
Remaining exterior scales &
The last step of Section~\ref{sec:tight} identifies the
shared label and recovers \eqref{eq:shape}.\\
\bottomrule
\end{tabular}
\end{center}
\subsection{Balancing the columns}
We use the reciprocal balancing of \cite[\S3]{AK12}, taking maxima over the force components alone. Our ordered differences have the opposite sign. Choose the rescaling so that
\[
              \max_{s<u}|Z_{su}|=\max_{s<u}|W_{su}|=H=\eps^{-2}.
\]
If the original force maxima are $A_*,B_*>0$, multiply $z$ by $\sqrt{B_*/A_*}$ and $w$ by its reciprocal. Then $H=\sqrt{A_*B_*}$. Including the positions in the respective maxima as in \cite{AK12} changes the scales by at most fixed factors. All coordinates are $O(H)$ by the force equations, so $H\to\infty$. The identities
\begin{equation}\label{eq:products}
 Z_{su}W_{su}=r_{su}^{-4},\qquad
 w_{su} Z_{su}=z_{su} W_{su}=r_{su}^{-1}
\end{equation}
give $|r_{su}|\ge\eps$. Call a pair $z$-maximal if $|Z_{su}|\asymp H$ and $w$-maximal if $|W_{su}|\asymp H$. After passage to a subsequence every nonmaximal entry in its column is $o(H)$. A $z$-component is a connected component for the $z$-maximal pairs, with isolated labels included. Define $w$-components similarly.

A pair is maximal in both columns precisely when $|r_{su}|\asymp\eps$, or equivalently when $z_{su},w_{su}=O(\eps)$. In that case both differences have modulus comparable to $\eps$. The last description, with equality of labels allowed, defines an equivalence relation. We call a nonsingleton class a \emph{tight cluster}. A pair maximal only in $z$ satisfies
\begin{equation}\label{eq:single}
 |r_{su}|=O(1),\quad |z_{su}|\asymp H|r_{su}|^3,\qquad
 |w_{su}|\asymp 1/(H|r_{su}|)=o(\eps) .
\end{equation}
In particular $\eps=o(|z_{su}|)$. Indeed $|z_{su}|=O(H)$ and $|r_{su}|/\eps\to\infty$. The analogous statements hold with the columns exchanged.

Assume for the rest of this section that there is no tight cluster. Along a path in a $z$-component the $w$ differences are $o(\eps)$, and conversely. Thus a $z$-component and a $w$-component meet in at most one label. Put $a_s=\lim z_s/H$, $b_s=\lim w_s/H$. By summing the force equations within each component we have
\begin{equation}\label{eq:component}
 \begin{aligned}
 &b_s\ \text{constant on each $z$-component }G,\qquad
                 \sum_{s\in G}m_s a_s=0,\\
 &a_s\ \text{constant on each $w$-component }G,\qquad
                 \sum_{s\in G}m_s b_s=0.
 \end{aligned}
\end{equation}
For a two-element $z$-component $\{s,u\}$ each endpoint has exactly one maximal force in that column. The others are $o(H)$, so neither endpoint has zero leading coordinate. By mass balance $a_s,a_u$ differ. Subtraction of their equations gives $r_{su}^3\to m_s+m_u$. A singleton $z$-component has $a_s=0$.

\subsection{A component of size two}

\begin{lemma}\label{lem:pairs}
In the absence of tight clusters, a two-element component in either column is incompatible with a pole of a squared radius.
\end{lemma}

\begin{proof}
Let $A$ be a two-element $z$-component and $R$ its complement. Each column has at least one maximal pair. If $R$ is one $z$-component, every nonsingleton $w$-component is a pair meeting both $A$ and $R$. One such pair forces $b_s\ne0$ throughout both sets, by \eqref{eq:component}. This would partition five labels into pairs.

If $R$ consists of a pair and a singleton in the $z$ column, the singleton is the only label with $a_s=0$. It must be a singleton also in $w$. A nonsingleton $w$-component must join the two $z$ pairs and forces nonzero $b_s$ on both of them. Thus the four labels form an alternating cycle. The remaining possibility is that $R$ consists of three singleton $z$-components. We treat these two cases separately.

\smallskip
\noindent\emph{Three singletons in the $z$ column.}
For $s\in A$, $u\in R$ we have $|z_{su}|\asymp H$ and $Z_{su}=o(H)$. Thus $|r_{su}|\to\infty$ and $W_{su}=o(1/H)$ by \eqref{eq:products}. Summing within each set gives $C_{A,w},C_{R,w}=o(1/H)$. The $w$ difference within $A$ is $O(1/H)$, so its two squared radii are bounded. By \eqref{eq:group} the weighted sum of the three squared distances within $R$ is bounded. Also $U_R$ is bounded since the potential between the sets tends to zero. These two bounds concern weighted sums. Cancellation between complex terms must still be allowed.

If all three distances in $R$ tend to zero, only the internal inertia of $A$ survives in \eqref{eq:group}. For a pair of masses $m_s,m_u$ with $r_{su}^3\to B_A$, its limiting internal inertia has modulus $m_sm_u/B_A^{1/3}$. This contradicts \eqref{eq:const} and \eqref{eq:block} with the remaining labels singletons.

If a distance in $R$ diverges, at least two must diverge by the bounded weighted sum. If all three diverge, only $A$ contributes to the limiting potential, again impossible. Otherwise the third distance, say $r_{su}$, has a finite nonzero limit by boundedness of $U_R$. Let $\nu=\max_{v\in R}|w_v|$. Then $H\nu\to\infty$ by the diverging distance. Divide the $w$ equations on $R$ by $\nu$. The terms from $A$ vanish in the limit, as do those from diverging distances inside $R$. The limiting vector has maximum modulus one and is fixed by the operator of the single pair $su$. Its only possible nonzero eigenvalue is $(m_s+m_u)\delta_{su}^0$, so $r_{su}^3\to m_s+m_u$. The limiting potential of two disjoint pairs again contradicts \eqref{eq:block} and \eqref{eq:const}.

Now suppose all three distances in $R$ are bounded, with at least one nonzero limit. Write $\nu=\max_{s\in R}|w_s|$ and $A_z=\max_{s,u\in R}|z_{su}|$. Since $z_s=o(H)$ on $R$, we have $H\nu\to\infty$. The $w$ span is comparable to $\nu$ by the estimate on $C_{R,w}$. We claim $A_z \nu\asymp1$. Normalize the differences in each column by their span, subtracting a common base point first. Both limiting columns are nonconstant, so some pair differs in both. Indeed, if a pair differing in the first column agrees in the second, choose a third point differing from it in the second column. It must differ from one endpoint in the first column as well. For the resulting pair $|r_{su}|^2\asymp A_z \nu$. This proves the upper bound, and the nonzero limiting distance gives the lower bound.

Exactly one vanishing distance would make $U_R$ unbounded. If two vanish, choose $s$ incident to just one vanishing distance $r_{su}$. The $w$ equation gives $|w_{su}|=O(\nu|r_{su}|^3)$, hence $|z_{su}|\gg1/\nu$, contradicting the bound on $A_z \nu$. Thus all three distances stay away from zero. Choose $s$ with $|w_s|\asymp \nu$. Its internal $z$ forces are $O(A_z)$, and its external ones are $o(1/\nu)$ by \eqref{eq:products}, since $w_u=O(1/H)$ on $A$. Consequently $z_s=O(1/\nu)$ and the same holds throughout $R$ by the span estimate. All squared radii are bounded.

\smallskip
\noindent\emph{The alternating cycle.}
This is the four-cycle estimate corresponding to Diagram~3 of \cite{LL26a}. We include the argument. Number the four labels cyclically so that $12,34$ are the two $z$ pairs and $23,41$ are the two $w$ pairs. Each side has limiting distance cube equal to the sum of its endpoint masses. Both leading coordinates differ across each diagonal and between each vertex and the fifth point. Hence the remaining distances diverge. We have $a_1=a_4$, $a_2=a_3$ and $m_1a_1+m_2a_2=m_3a_3+m_4a_4=0$, so $m_1m_3=m_2m_4$. For $B=\sum_{i=1}^4m_i$ this gives
\[
 (m_1,m_2,m_3,m_4)/B=(uv,u(1-v),(1-u)(1-v),(1-u)v)
\]
with $u=(m_1+m_2)/B$, $v=(m_1+m_4)/B$ in $(0,1)$. Put $P'=u(1-u)$, $Q'=v(1-v)$, and $f(x)=x^{5/3}+(1-x)^{5/3}$. The tangent bound on $x^{2/3}$ at $1$ gives $f(x)\le1-4x(1-x)/3$. Summing the absolute values of the four limiting potential terms yields
\begin{align*}
 U_0/B^{5/3}&\le Q'f(u)+P'f(v)\le P'+Q'-\tfrac83 P'Q'\\
 &<P'+Q'-2P'Q'=\sum_{1\le i<j\le4}m_i m_j/B^2 .
\end{align*}
Applying \eqref{eq:block} to the four vertices and the singleton $\{5\}$ now contradicts \eqref{eq:const}.
\end{proof}

\subsection{Two triples meeting at one point}

\begin{lemma}\label{lem:triples}
If there is no tight cluster, the estimates \eqref{eq:shape} hold after a possible exchange of columns and relabeling.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:pairs}, every nonsingleton component has at least three labels. Since each column has such a component and two from opposite columns intersect in at most one label, the only possibility is a $z$-triple $\{k,l,h\}$ and a $w$-triple $\{i,j,h\}$. Their common label satisfies $a_h=b_h=0$ by \eqref{eq:component} and the singleton components in the opposite columns.

Consider the $z$-triple. If $a_k,a_l$ are not both zero, they are nonzero and distinct by mass balance. All three $z$ differences have modulus comparable to $H$. On a maximal pair the corresponding $w$ difference is $O(1/H)$, hence this holds on the whole triple by connectivity. All three distances are bounded and stay away from zero, since otherwise some $|Z_{su}|$ would exceed $H$.

If $a_k=a_l=0$, each vertex must have at least two maximal forces to cancel in its $z$ equation. All three pairs are $z$-maximal and their distances tend to zero by \eqref{eq:single}. These distances are comparable. Indeed the pairs realizing the largest order of $z$ difference realize the largest order of distance, and those realizing the largest order of $w$ difference realize the smallest order of distance. In each column at least two pairs have differences comparable to the maximum, since the three differences sum cyclically to zero. Among three pairs these two sets of size at least two intersect. Thus the largest and smallest distance moduli are comparable.

The same alternatives hold on the $w$-triple. Put $L=\max_{p=k,l}|z_{ph}|$ and $K=w_{ij}$. Within each triple all three differences in its principal column are comparable in modulus to the corresponding span $L$ or $|K|$, both much larger than $\eps$. The other differences are $o(\eps)$. Hence the four distances $r_{sp}$, $s=i,j$, $p=k,l$, have modulus comparable to $\sqrt{L|K|}$. Some distance diverges, so $L|K|\to\infty$. All $z,w$ coordinates are $O(L),O(|K|)$, respectively, by the center equations.

If both triples contract, use \eqref{eq:torque} with $J=\{k,l\}$. The two ratios in parentheses are bounded and all four denominators $r_{ps}$ diverge. Thus
\[
 I=\sum_{p=k,l}m_p w_{ph}z_p+\sum_{s=i,j}m_s z_{sh}w_s+o(1)=o(1),
\]
since $|w_{ph}|\asymp |r_{ph}|^2/L$ and $|z_{sh}|\asymp |r_{sh}|^2/|K|$. This contradicts $I=U_0>0$. If the $z$-triple has all distances comparable to one, the $w$ equations at $k,l$ give $w_k,w_l=O(1/L)$ by \eqref{eq:products}, and then $w_h=O(1/L)$ by the internal differences. If both triples have this property, the analogous estimate on the other triple bounds all five $T_n$. Thus just one triple contracts. Taking it to be the $w$-triple gives \eqref{eq:shape}.
\end{proof}

\section{The local form in the presence of a tight cluster}\label{sec:tight}

Retain the balanced normalization of Section~\ref{sec:groups}. We now suppose there is a tight cluster.

\begin{lemma}\label{lem:sizes}
There is exactly one tight cluster, and it consists of three labels.
\end{lemma}

\begin{proof}
Between two distinct equivalence classes there cannot be both a $z$-maximal and a $w$-maximal pair. A $z$-maximal pair between them has $\eps=o(|z_{su}|)$ by \eqref{eq:single}, so every $z$ difference between those classes is much larger than $\eps$. A $w$-maximal pair would require a $z$ difference of order $o(\eps)$.

A two-element tight cluster needs an external maximal pair in each column. Otherwise subtraction of its two equations in that column would equate a difference of order $O(\eps)$ to a nonzero mass sum times a maximal force plus $o(H)$. This excludes a two-element and a three-element cluster together. If there are two two-element clusters and a maximal pair between them, both clusters must connect to the fifth label by maximal pairs in the other column. The triangle inequality through that label contradicts the large difference between the clusters in the first column. If there is no maximal pair between them, the fifth label cannot supply both columns to either cluster. A single two-element cluster with three singleton classes would leave only one term of order $\eps^{-1}$ in $U$, impossible by \eqref{eq:const}. A five-element cluster is impossible since some distance diverges.

Suppose a tight cluster $G$ has four elements. Let $B=B_G$ and $k$ be the remaining label. Write $X=z_k-C_{G,z}$, $Y=w_k-C_{G,w}$. If $\eps=o(\min\{|X|,|Y|\})$, all four exterior distances are comparable and hence diverge. Dividing the $z$ equation at $k$ by $X$ gives $B/M$ on the left and a quantity tending to zero on the right. Thus, interchanging columns if necessary, $Y=O(\eps)$, all $w_s=O(\eps)$, and $L=|X|$ satisfies $\eps L\to\infty$. A bounded distance $r_{ks}$ requires $w_{ks}=O(1/L)=o(\eps)$. There is at most one such label $s\in G$ since all internal $w$ differences in $G$ have modulus comparable to $\eps$. The equation at $k$ divided by $X$ now requires exactly one such label $h$, with $\delta_{kh}\to B/(M m_h)$. Every $W_{sk}$ is $O(1/L)$ by \eqref{eq:products}. Thus \eqref{eq:internal} gives $U_G=o(1)$, and
\[
           M^{1/3}U_0=m_k m_h^{2/3}B^{1/3}\le m_k B<E .
\]
This contradicts \eqref{eq:const} and proves the lemma.
\end{proof}

\subsection{The two exterior labels}
We now measure both coordinate differences from the center of the tight triple. Let $G$ be the tight triple, $B=B_G$, $(C_z,C_w)$ its mass center, and $k,l$ the exterior labels of masses $c,d$. Set
\[
 \begin{aligned}
 &X_{G,p}=z_p-C_z,\qquad Y_{G,p}=w_p-C_w\qquad(p=k,l),\\
 &L_0=\max(\eps,|X_{G,k}|,|X_{G,l}|),\qquad N_0=\max(\eps,|Y_{G,k}|,|Y_{G,l}|).
 \end{aligned}
\]
We have $L_0N_0\to\infty$ by the diverging distance. A \emph{connection} will mean a pair $ps$ with $p=k,l$, $s\in G$ and $r_{ps}$ bounded. The seven pairs outside the internal pairs of $G$ will be called exterior pairs. These include $kl$.

\begin{lemma}\label{lem:scales}
There is a connection. After exchanging columns and exterior labels if necessary, we have $\eps=o(\rho_G)$ and
\begin{equation}\label{eq:scales}
 w_n=O(\eps)\ \text{for all }n,\qquad
       \rho_G:=|X_{G,k}|\le |X_{G,l}|=L_0,\qquad \eps L_0\to\infty .
\end{equation}
Moreover,
\begin{equation}\label{eq:one}
 |U_G|\le C\eps^2+C\frac{\eps}{\rho_G}
                    \sum_{\substack{p=k,l\\s\in G}}\frac1{|r_{ps}|}
\end{equation}
for a constant $C$. In particular no exterior distance tending to zero can be of strictly smaller order than every other exterior distance.
\end{lemma}

\begin{proof}
If there is no connection, take $\eps=o(N_0)$ by interchanging columns. All $W_{sp}$ between $G$ and the exterior labels are $o(N_0)$ since their distances diverge. Summation on $G$ gives $C_w=o(N_0)$. The center equation $M C_w=-cY_{G,k}-dY_{G,l}$ implies that $|w_k|,|w_l|,|w_{kl}|$ and all $|w_{ps}|$, $s\in G$, are comparable to $N_0$. Subtracting the exterior $w$ equations gives $r_{kl}^3\to c+d$. The cross terms $Z_{sp}$ are $o(1/N_0)$ by \eqref{eq:products}, hence $C_z=o(1/N_0)$. The mass center of the pair $kl$ is $-B(C_z,C_w)/(c+d)$. Thus in \eqref{eq:group} only the internal inertia of $kl$ survives, contradicting \eqref{eq:block} and \eqref{eq:const}.

Suppose now $\eps=o(\min\{L_0,N_0\})$. Write $x_p=\lim X_{G,p}/L_0$, $y_p=\lim Y_{G,p}/N_0$. A connection at $p$ gives $x_py_p=0$. After exchanges we can take $x_k=0$, $x_l\ne0$. Expanding the inertia about $(C_z,C_w)$ gives
\begin{equation}\label{eq:outerI}
 I=cX_{G,k}Y_{G,k}+dX_{G,l}Y_{G,l}-\frac{(cX_{G,k}+dX_{G,l})(cY_{G,k}+dY_{G,l})}{M}+O(\eps^2).
\end{equation}
Division by $L_0N_0$ gives $c y_k=(c+B)y_l$. Thus both $y_l$ and $y_l-y_k$ are nonzero. Every distance from $l$ diverges. Its $z$ equation gives $z_l/L_0\to0$, whereas the center equation gives $(M-d)x_l/M\ne0$. We may therefore arrange $N_0=O(\eps)$. The center equation bounds all $w_n$ by $O(\eps)$. If some $X_{G,p}=O(\eps)$, that label would belong to $G$. Ordering the exterior labels proves \eqref{eq:scales}.

For $s\in G$ we have $|z_{ps}|\asymp |X_{G,p}|\ge\rho_G$ and $W_{sp}=1/(r_{sp}z_{sp})$. Applying \eqref{eq:internal} with any $h\in G$ gives \eqref{eq:one}. If an exterior distance $r_f\to0$ satisfied $r_f/r_g\to0$ for each of the other six exterior pairs $g$, then \eqref{eq:one} gives
\[
 |r_fU_G|\le C|r_f|\eps^2+
 C\frac{\eps}{\rho_G}
 \sum_{\substack{p=k,l\\s\in G}}\left|\frac{r_f}{r_{ps}}\right|=o(1).
\]
Here each quotient is bounded, including the possible term equal to one, and $\eps/\rho_G\to0$. This estimate is for the entire internal potential. Multiplying $U=U_0$ by $r_f$ would leave only the positive mass product of $f$ in the limit, a contradiction. This argument alone does not exclude several exterior pairs vanishing at the same rate.
\end{proof}

Whenever $\eps|X_{G,p}|\to\infty$, there is at most one connection at $p$. Indeed any such pair has $w_{ps}=O(1/|X_{G,p}|)=o(\eps)$, whereas distinct elements of $G$ have $w$ differences of order $\eps$. We next compare $|X_{G,k}|,|X_{G,l}|$ and $|z_{kl}|$.

\begin{lemma}\label{lem:unequal}
The exterior spans satisfy $\rho_G\asymp L_0$.
\end{lemma}

\begin{proof}
Suppose $\rho_G=o(L_0)$. Then $z_l/X_{G,l}\to(M-d)/M$ and $z_{ls}/X_{G,l}\to1$ for all $s\ne l$. Dividing the $z$ equation at $l$ by $X_{G,l}$ shows that at least one distance from $l$ is bounded. The only way two can be bounded is that they are $r_{lk},r_{lh}$ with $h\in G$. In that event $w_{kh}=w_{lh}-w_{lk}$ gives
\begin{equation}\label{eq:short}
 |r_{kh}|^2=O\left(\frac{\rho_G}{L_0}
                   \max(|r_{lk}|^2,|r_{lh}|^2)\right).
\end{equation}
If one of $r_{lk},r_{lh}$ tends to zero, the divided $z$ equation at $l$ forces both to tend to zero at comparable rates. Otherwise they are both bounded away from zero. In either case $r_{kh}$ tends to zero and is of strictly smaller order than both. The two other distances from $k$ to $G$ have squared moduli comparable to $\rho_G\eps$ since $w_{kh}=O(1/L_0)=o(\eps)$. In contrast, \eqref{eq:short} gives $|r_{kh}|^2=O(\rho_G/L_0)=o(\rho_G\eps)$ because $\eps L_0\to\infty$. The other two distances from $l$ diverge. This contradicts Lemma~\ref{lem:scales}.

There is therefore just one bounded distance $r_{lg}$ from $l$, where $g\in G\cup\{k\}$. Its two force equations imply
\[
 \delta_{lg}\to\frac{M-d}{M m_g},\qquad
 X_{G,l}w_l=\frac{m_g}{r_{lg}}+o(1).
\]
In the second equality we used $W_{ls}=1/(r_{ls}z_{ls})$. As $w_{lg}=O(1/L_0)$ we have $w_l,w_g=O(1/L_0)$. Expanding $I=\sum_n m_n(z_n-C_z)w_n$ and using \eqref{eq:scales} on $G$ gives
\begin{equation}\label{eq:unequal}
                  I=\frac{d m_g}{r_{lg}}+cX_{G,k} w_k+o(1).
\end{equation}
The modulus of the first term times $M^{1/3}$ tends to $d m_g^{2/3}(M-d)^{1/3}\le d(M-d)<E$. Thus $|X_{G,k} w_k|\asymp1$ by \eqref{eq:const}. In particular $g\ne k$, so $r_{kl}$ diverges, and $\eps\rho_G$ is bounded away from zero.

If $\eps\rho_G\to\infty$, then $|w_k|\asymp1/\rho_G$, $w_g=o(1/\rho_G)$, and $|r_{kg}|\asymp1$. The two other distances from $k$ to $G$ diverge. If $\eps\rho_G\asymp1$, at most one distance from $k$ to $G$ can tend to zero, since this would require a $w$ difference of order $o(\eps)$. Lemma~\ref{lem:scales} excludes this single vanishing distance. In both cases all $Z_{ks}$ with $s\in G$ are $O(\rho_G)$. Since $Z_{kl}=o(L_0)$ as well, the $z$ equation gives $z_k/X_{G,l}\to0$. The center equation gives $-d/M$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:close}
The exterior difference satisfies $|z_{kl}|\asymp L_0$.
\end{lemma}

\begin{proof}
Suppose $z_{kl}=o(L_0)$. Now $|X_{G,k}|,|X_{G,l}|\asymp L_0$ by Lemma~\ref{lem:unequal}, so each exterior label has at most one connection. If a distance $r_{ps}$ on a connection tends to zero, the $z$ equation at $p$ requires
\[
              \frac{|\delta_{kl}|}{|\delta_{ps}|}
                        \asymp\frac{L_0}{|z_{kl}|}\longrightarrow\infty .
\]
Indeed the term from $s$ is of order $L_0|\delta_{ps}|$ and the only other term able to balance it is the force from the other exterior label. This holds for every vanishing connection. Thus any vanishing exterior distance would make $r_{kl}$ strictly smaller in order than all six others, contrary to Lemma~\ref{lem:scales}.

We have $z_p/X_{G,p}\to B/M$ for $p=k,l$, and the $kl$ contribution to each $z$ equation is $o(L_0)$. Hence both labels have connections, say $ku,lv$, and
\[
                  m_u\delta_{ku},\,m_v\delta_{lv}\longrightarrow B/M.
\]
If $u=v$ then $w_{kl}=O(1/L_0)$, which gives $r_{kl}\to0$. This was excluded above. Thus $u\ne v$ and $|w_{kl}|\asymp\eps$. All $W_{ps}$ for $s\in G$ are $O(1/L_0)=o(\eps)$. Subtracting the exterior $w$ equations gives $r_{kl}^3\to c+d$. Now \eqref{eq:one} implies $U_G=o(1)$, and the limiting potential satisfies
\begin{equation}\label{eq:close}
 M^{1/3}U_0\le cd\left(\frac M{c+d}\right)^{1/3}
                    +B^{1/3}(c m_u^{2/3}+d m_v^{2/3}).
\end{equation}
In this case the two attachments are distinct, so the concavity estimate below uses $m_u+m_v\le B$ with no mass counted twice. The excess of the first term over $cd$ is at most $Bcd/(3(c+d))\le B\min(c,d)/3$. The deficit of the second from $(c+d)B$ is at least
\[
 \min(c,d)B^{1/3}\bigl(2B^{2/3}-m_u^{2/3}-m_v^{2/3}\bigr)
       \ge B\min(c,d)(2-2^{1/3}),
\]
by concavity and $m_u+m_v\le B$. Since $2-2^{1/3}>1/3$, the right side of \eqref{eq:close} is less than $cd+(c+d)B<E$. This violates \eqref{eq:const}.
\end{proof}

\subsection{Identification of the common label}\label{subsec:identify}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:shape}]
By Lemmas~\ref{lem:unequal} and~\ref{lem:close}, $|X_{G,k}|,|X_{G,l}|,|z_{kl}|\asymp L_0$. If any exterior distance tends to zero, divide the exterior $z$ equations by $L_0$. In each, only the $kl$ pair and at most one connection can contribute unbounded terms. All the corresponding $z$ differences have modulus comparable to $L_0$. Thus $r_{kl}$ and the distances on two connections must tend to zero at comparable rates. The three $w$ differences are $o(1/L_0)=o(\eps)$, so the two connections end at the same $h\in G$.

For $p=k,l$ and $s\in G\setminus\{h\}$, we then have $|z_{ps}|\asymp L_0$ and $|w_{ps}|\asymp\eps$. These four distances diverge. In \eqref{eq:torque} with $J=\{k,l\}$ the ratios are bounded, so the right side is $o(1)$. As $z_p=O(L_0)$ and all $w_n=O(\eps)$,
\[
 I=\sum_{p=k,l}m_p w_{ph}z_p
    +\sum_{s\in G}m_s z_{sh}w_s+o(1)=o(1)+O(\eps^2).
\]
This contradicts $I=U_0>0$.

Every exterior distance is therefore bounded away from zero. By \eqref{eq:products} the exterior $w$ equations give $w_k,w_l=O(1/L_0)$. There is a connection $ph$ by Lemma~\ref{lem:scales}, so $w_h=O(1/L_0)$ as well. Thus the three distances $r_{kl},r_{kh},r_{lh}$ are bounded above and below in modulus by positive constants. Write $G=\{i,j,h\}$ and take $K=w_{ij}$, $L=\max_{p=k,l}|z_{ph}|$. We have $|K|\asymp\eps$, $L\asymp L_0$, and $L|K|\to\infty$. Each internal difference of $G$ has modulus comparable to $\eps$ in either column. For $s=i,j$ and $p=k,l$, the squared modulus $|r_{sp}|^2$ is comparable to $L_0\eps$. These are \eqref{eq:shape}.

Together with Lemma~\ref{lem:triples} this covers all cases. In both constructions $T_h,T_k,T_l$ are bounded, since all $z_n=O(L)$. Meromorphicity makes boundedness on this subsequence sufficient to exclude poles of those three functions. At least one squared radius has a pole, and $\sum_n m_nT_n=U_0$ then forces both $T_i$ and $T_j$ to have poles. Interchanging $i,j$ if needed places the originally prescribed label at $i$.
\end{proof}

This proves the local lemma used in Proposition~\ref{prop:descent} and completes the proof of Theorem~\ref{thm:main}.
\section*{Acknowledgements}
\begin{sloppypar}
The first named author is partially supported by the National Key Research and Development Program of China (NKPs) [Grant Number 2024YFA1013201], the Natural Science Foundation of Chongqing (NSFCQ) [Grant Number \mbox{CSTB2024NSCQ-LZX0040}], and the Special Project of Chongqing Municipal Science and Technology Bureau [Grant Number 2025CCZ015].

\par\bigskip
\noindent\textbf{Declaration of AI use}\par\nobreak\smallskip

This manuscript was prepared and revised with the assistance of OpenAI's Codex, including help with proof analysis, mathematical exposition, notation, reference checking, and typesetting. The authors take full responsibility for the content.
\end{sloppypar}

\urlstyle{same}

\end{document}